\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in,headheight=14.5pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,xcolor,fancyhdr}
\definecolor{ink}{HTML}{18475A}
\usepackage[colorlinks,allcolors=ink,pdfauthor={Zhongpai Gao},
 pdftitle={Uniform prime sums for finite Frobenius twists of elliptic curves}]{hyperref}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\newcommand{\C}{\mathbb C}
\newcommand{\T}{\mathbb T}
\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}
\newcommand{\one}{\mathbf 1}
\newcommand{\gal}{\operatorname{Gal}}
\newcommand{\tr}{\operatorname{tr}}

\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\ii}{\mathrm i}

\newcommand{\Nm}{\mathrm N}
\newcommand{\HH}{\mathrm{SU}(2)}
\newcommand{\Pin}{\mathrm{Pin}(2)}
\newcommand{\dd}{\,\mathrm d}

\newcommand{\OA}{\textup{[EC]}}

\newcommand{\Pgood}{\mathcal P}
\newcommand{\muq}{\mu}
\newcommand{\nuq}{\nu}

\title{\vspace{-2.2em}\color{ink}\Large\bfseries
Uniform prime sums for finite Frobenius twists\\[3pt] of elliptic curves}
\author{Zhongpai Gao}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Fix an elliptic curve over the rationals. How much freedom do we
have to choose the primes when averaging its normalized traces?
For a finite Galois extension $F/\Q$, group the good unramified
primes up to $x$ by Frobenius class. In each class choose any
disjoint intervals, even after seeing the traces. Square the sum
on each interval, divide by the size of the class and add over
all intervals and classes. The result is
$O_E(x(\log(2x)+\log\operatorname{rd}(F))^2)$, where
$\operatorname{rd}(F)$ is the root discriminant. The bound is
uniform in the field. In the CM case a quadratic enlargement suffices. We also prove a corresponding estimate for each
normalized finite character and each fixed positive angular
frequency. We use the arithmetic inequalities of OpenAI and Chen.
The main step encodes all the interval choices in a single
inner product at each scale.
\end{abstract}

\section{The cost of changing the field}
For a good prime $p$ of an elliptic curve $E/\Q$ put
$a_p=p+1-\#E(\F_p)$. Consider the sum
\[
 \sum_{\substack{p\le x\\p\text{ splits completely in }F}}
           \frac{a_p}{\sqrt p},
\]
where bad primes are left out. For each fixed Galois extension $F/\Q$,
Chen's results give a bound of order $\sqrt x\log(2x)$
\cite[Theorems 1.1 and 8.1]{Chen}. If we change the field with $x$,
we need to know how the constant changes. This paper gives a bound
in terms of
\[
 d=[F:\Q],\qquad R_F=d^{-1}\log|\operatorname{disc} F|.
\]
For instance, in any family of bounded root discriminant the same
bound works for all the fields at once. For a concrete comparison,
let $S_F(x)$ count good unramified primes up to $x$ that split
completely. If $S_F(x)/(\sqrt x\log(2x))\to\infty$ along such a
family, the mean normalized trace over these primes tends to zero.
This follows by division. The estimate alone gives no lower bound
on $S_F(x)$.

\paragraph{The weights.}
Let $\Gamma=\gal(F/\Q)$ and let $\Pgood$ consist of the good
primes unramified in $F$. Write $f_p$ for arithmetic Frobenius
up to conjugacy. Use a unitary representation $\tau$ of $\Gamma$
of dimension $n\ge1$ and put $\chi(c)=\tr\tau(c)/n$.
Fix an integer $m\ge1$. Write $2\cos\theta_p=a_p/\sqrt p$.
We use the following weights at prime powers.
\begin{itemize}
\item If $E$ has no complex multiplication, set
$A_m(p^r)=\sum_{k=0}^m e^{\ii(m-2k)r\theta_p}$. This is the
trace of the $r$th power in the $m$th symmetric power.
\item If $E$ has complex multiplication (CM) by an order in $K$,
assume $K\subseteq F$. At split primes of $K$ put
$A_m(p^r)=2\cos(mr\theta_p)$. At inert primes use zero for odd
$r$ and $2(-1)^{mr/2}$ for even $r$.
\end{itemize}
The CM choice keeps the two opposite circle weights and omits the
constant weight that occurs in even symmetric powers. Both conventions
give $A_1(p)=a_p/\sqrt p$.

\begin{theorem}\label{thm:main}
For $x\ge2$ put $L=\log(2x)$. Uniformly in $F$, $\tau$ and $x$,
\begin{align}
 \left|\sum_{\substack{p\in\Pgood,\ r\ge1\\p^r\le x}}
   (\log p) A_m(p^r)\chi(f_p^r)\right|
 &\ll_{E,m}\sqrt x\,L(L+R_F),\label{eq:power}\\
 \left|\sum_{p\in\Pgood,\ p\le x} A_m(p)\chi(f_p)\right|
 &\ll_{E,m}\sqrt x\,(L+R_F).\label{eq:prime}
\end{align}
\end{theorem}

We can choose intervals separately for different conjugacy classes.
For an interval $B\subseteq[2,x]$ and a single class $C$, put
\[
 T_C(B)=\sum_{\substack{p\in\Pgood\cap B\\ f_p\in C}}A_m(p),
 \qquad T_\chi(B)=\sum_{p\in\Pgood\cap B}A_m(p)\chi(f_p).
\]
For any such sum $T$ write
\[
 V_x(T)^2=\max_{\mathcal B}\sum_{B\in\mathcal B}|T(B)|^2,
\]
where the maximum ranges over disjoint intervals in $[2,x]$.
Only their integer points matter. This measures how large the
fluctuations can be when the endpoints are chosen from the data.

\begin{theorem}[Different intervals in every class]\label{thm:variation}
With the conventions of Theorem~\ref{thm:main},
\[
 \sum_{C}\frac{V_x(T_C)^2}{|C|}
      + V_x(T_\chi)^2 \ll_{E,m} x(L+R_F)^2 .
\]
For sums over $p\in\Pgood$ and $r\ge1$ with $p^r\in B$, replace $f_p$ by $f_p^r$ and $A_m(p)$
by $(\log p) A_m(p^r)$ in both definitions. The same estimate then
holds with an extra factor $L^2$ on the right.
\end{theorem}

The maximizing partitions may differ from class to class.
Orthogonality at a single endpoint does
not permit this interchange of the class sum and the maximum.
Conversely the first term alone would bound a normalized irreducible
character of dimension $n$ by Cauchy--Schwarz with the extra factor
$\sqrt d/n$ in the unsquared estimate. We prove the two bounds in
parallel.

The normalized regular character is the indicator of the identity.
This proves the assertion about complete splitting. More generally
we have the following bound for a union of conjugacy classes.

\begin{corollary}\label{cor:classes}
For any conjugacy stable $C\subseteq\Gamma$,
\[
 \left|\sum_{\substack{p\in\Pgood,\ p\le x\\f_p\in C}} A_m(p)\right|
 \ll_{E,m} \sqrt{|C|x}\,(\log(2x)+R_F).
\]
\end{corollary}
\begin{proof}
Expand $\one_C=\sum_\pi b_\pi\tr\pi$ in irreducible characters.
Orthogonality gives $\sum|b_\pi|^2=|C|/d$, while
$\sum(\dim\pi)^2=d$. Cauchy--Schwarz bounds the cost
$\sum|b_\pi|\dim\pi$ of applying \eqref{eq:prime} by $\sqrt{|C|}$.
\end{proof}

\newpage
\begin{corollary}\label{cor:cm}
In the CM case both theorems hold also when $K\not\subset F$.
\end{corollary}
\begin{proof}
In this case $F'=FK$ has group $\Gamma\times\gal(K/\Q)$.
Products of integral bases span an order with discriminant
$\operatorname{disc}(F)^2\operatorname{disc}(K)^d$ by the tensor
product formula for trace matrices. Thus $R_{F'}\le R_F+R_K$.
Inflate $\tau$ along the projection to $\Gamma$. Each class $C$
has two lifts of size $|C|$. Use the same list on both lifts and
apply $|u+v|^2\le2(|u|^2+|v|^2)$ before summing. Primes omitted
in the enlargement divide the fixed discriminant of $K$.
Their powers have total absolute weight $O_{E,m}(L)$ and each
power enters at most one interval in its class.
\end{proof}

\paragraph{Choosing the intervals.}
For one common interval, column orthogonality gives
\[
 \sum_C\frac{|T_C(B)|^2}{|C|}
 =\frac1d\sum_{\pi\ {\rm irreducible}}
   \left|\sum_C T_C(B)\tr\pi(C)\right|^2.
\]
Thus Theorem~\ref{thm:main} already gives the estimate on the
left for $B=[2,x]$. With Theorem~\ref{thm:variation} we can
maximize the interval sum separately in each class.

For instance, take any \(E\) and
\(F=\Q(\zeta_q)\) for \(q\ge2\). We have \(R_F\le\log q\), since
\(\Phi_q'(\zeta_q)\) divides \(q\) by differentiating
\(X^q-1\), and the field discriminant divides that of the power
basis. The group is abelian. Let
$S_a(B)=\sum_{p\in B,\ p\ {\rm good},\ p\equiv a\bmod q} A_m(p)$.
Theorem~\ref{thm:variation} and Cauchy--Schwarz give
\[
 \sum_{a\in(\Z/q\Z)^\times} V_x(S_a)^2
 \ll_{E,m} x\log^2(2qx),\qquad
 \sum_{a\in(\Z/q\Z)^\times} V_x(S_a)
 \ll_{E,m} \sqrt{x\varphi(q)}\log(2qx).
\]
Omit primes dividing $q$ even if unramified. The correction in
the second sum is $O_m(\log(2q))$, which also bounds the change
in the Euclidean norm in the first estimate. In particular the
sum of the largest absolute interval biases is $o(\pi(x))$ for
$q=o(x/\log^4 x)$. For $q\le x$ and $t>0$ the fraction of reduced
classes with $V_x(S_a)>t\pi(x)/\varphi(q)$ is
$O_{E,m}(\varphi(q)\log^4(2x)/(t^2 x))$, by the first estimate.
The threshold uses the average class size. No lower bound for a
single class is required.

\paragraph{Relation to earlier work.}
Effective Sato--Tate estimates from hypotheses on motivic
$L$-functions are discussed by Bucur and Kedlaya \cite{BK}.
Hammonds et al.\ \cite{HKLMTW} study primes in arithmetic progressions.
A close precedent is Wong's estimate for a symmetric power weighted
by an Artin character \cite[p.~284, proof of Theorem 1.2]{Wong}.
He uses functoriality and GRH for the twists over totally real
fields and keeps track of the conductor. We instead use the
arithmetic inequalities in OpenAI \cite{EC} and Chen \cite{Chen}
for arbitrary Galois $F/\Q$. Chen already treats
finite labels, the CM component condition and sharp prime sums for
fixed representations. His number field theorem
\cite[Theorem 1.3]{ChenII} is substantially more general in the
underlying geometric objects. Chen's more recent polynomial
estimate \cite[Theorem~1.1]{Joint} includes many abelian varieties
and a class in a fixed extension. Its constants may depend on
the fixed arithmetic data. Our input here is the single-curve
construction of \cite{Chen}.

The pole theorem of OpenAI \cite[Section~9]{BSD} permits Artin
twists of integral Galois data. The estimate in Section~11 of the same paper entitled
\emph{Uniform estimate for twists of bounded order} treats smooth
tests of a fixed representation twisted by a character of bounded
order, subject to a restriction on the omitted primes. Here both
the order and dimension may vary. We seek a sharp cutoff with
explicit field dependence and a simultaneous estimate for intervals.
We make no new claim about the zeros of any fixed twist.
For comparison, Lewko and Lewko \cite{LL} study the corresponding
freedom to partition sums in arithmetic progressions, averaging
over moduli. Here the modulus or field is prescribed.

\paragraph{Plan.}
Sections~\ref{sec:input} and \ref{sec:sign} give a bound for
two sign tests that is uniform in $F$. In Section~\ref{sec:matrix}
we pass to vectors. Section~\ref{sec:sharp} assigns their coordinates
to intervals and group elements, then removes the weights.
Section~\ref{sec:CM} returns to fixed Euler products.

\section{The input from the arithmetic square}\label{sec:input}

Write $G=\HH$ in the non-CM case. In the CM case take
$G=\Pin=\T\sqcup\T j$ in the unit quaternions, with
$j^2=-1$ and $jzj^{-1}=\bar z$ on the unit circle $\T$.
Put $J=G\times\Gamma$ in the first case. In the second take the
subgroup of pairs $(g,c)$ for which the component of $g$ agrees
with the restriction of $c$ to $K$. Write $dy$ for Haar probability
on $J$, with $y=(g,c)$.

Here $t$ is a logarithmic frequency. A prime power
$p^r$ compares the data at $t$ and $t+r\log p$. The auxiliary
variable $u$ measures how much data we keep there. A box
$B=I\times(0,H)$ has length $\ell=|I|$ in frequency and mass
$H\ell$. We use the slot of \cite[\S7]{Chen}, the target of the
restriction map to $B$. A cut specifies a quotient of this target.
Its cost $C_w$ is the degree of the saturated quotient at width $w$,
divided by the common multiplier. All ranks below have the same
normalization. We use only the following consequences of the construction.

\begin{proposition}[Finite labels, after Chen]\label{prop:retain}
On every sufficiently short box the labels $c\in\Gamma$ give a
direct decomposition of the dual slot compatible with the elliptic
coordinate, subboxes and changes of width. Each part has rank
$H\ell/d$. For $A\subseteq\Gamma$ the cut selecting $c\in A$ satisfies
\begin{equation}\label{eq:cost}
 C_w(B,A)\le
 \frac{|A|}{d}\,H\int_I e^t\dd t
 \left[w+C_E H\{\log(2/\ell)+R_F\}\right]\qquad(w\ge H\ell).
\end{equation}
At a local evaluation the length of each part is its rank times
the duration. The upward comparison over $r\log p$ acts by
$y\mapsto y k_p^r$, where $k_p=(h_p,f_p)$ at that evaluation,
$2\re h_p=a_p/\sqrt p$. Here and below a fixed finite set of
auxiliary primes depending on $E$ may be excluded.
\end{proposition}

\begin{proof}
The decomposition and local statements are
\cite[Propositions 5.1 and 6.1]{Chen} for one curve.
We detail the dependence of (5.2) there on the field and the
convention for the local action.

Use the empty list of point labels in \OA~(6.57), with age bound
$H$. The coefficient of the logarithmic term depends only on $E$
and the absolute constant of \OA, Theorem 4.1, by
\OA, Proposition 6.22. The construction there includes every
fixed field in the exhaustion. We work with one $F$ at a time.
Limits in that construction need no rate uniform in $F$.
There are $d$ embeddings of $F$, each with weight $1/d$.
On a refinement to a finite Galois field $F'\supset F$ each
embedding has $[F':F]$ extensions, of total weight
$[F':F]/[F':\Q]=1/d$. Thus the rank on $B$ is $H\ell/d$
at every such refinement. We apply the cost estimate to the
coarse flag over $F$ itself. Its discriminant term in (6.57)
is $\log|\operatorname{disc} F|/[F:\Q]=R_F$.
The bound per unit rank is
\[
 \ell^{-1}\int_I e^t\dd t\,
       [w+C_E H\{\log(2/\ell)+R_F\}].
\]
The transfer in \OA, Lemma 6.14, applies to the specified flag
$\one_{\{c\}}(H-u)_+$, including its local charge tests.
In particular the local directness used here is part of the
transfer in \cite[\S5]{Chen}. Equality of generic ranks alone
would not give it. In passing to a filtration preserved by
the projections one sums over \emph{all} grades. At a step $U$
the two pieces of a dual cut $Y$ are $Y\cap U$ and $(Y+U)/U$.
Their ranks add to that of $Y$, and
\[
 \deg Y\le\deg(Y\cap U)+\deg(Y+U)-\deg U .
\]
Since dual cost is minus degree, this operation introduces no
factor. The passage from large width to a prescribed width uses
the affine slope $H\int_I e^t\dd t/d$ on each part, from its
rank on every subband. These are the cost steps in the proof of
\cite[(5.2)]{Chen}. Multiplying by the rank and summing over $A$
by nonnegativity and submodularity gives \eqref{eq:cost}.
In particular, the length $\ell$ in the rank cancels the
$\ell^{-1}$ above, and only the proportion $|A|/d$ remains.

For the direction of transport write $b$ for the raw embedding
index. In the upward direction it changes to $f_p^{-r}b$
by the crossing rule in \OA, Sections 6.27--6.28. Thus $c=b^{-1}$
changes to $cf_p^r$. The phase and the embedding use the same
local evaluation. In the CM case, after reducing to $\Pin$,
Chen corrects a component mismatch by left multiplication by $j$.
The mismatch is unchanged under right multiplication by $k_p$,
so the correction commutes with transport. This gives the stated
right action also in that case.
\end{proof}

\paragraph{Profiles and the degree inequality.}
A nonnegative function $P(t,y)$ selects $0<u<P(t,y)$. Call it
regular when the cut has finite cost. In the system above the
rank measure is $\dd t\,dy\,\dd u$ by \cite[Theorem 7.1]{Chen}.
Write
\[
 \muq(P)=\int P\dd t\,dy,\qquad
 \nuq(P)=\int e^tP\dd t\,dy,\qquad
 C_w(P)=w\nuq(P)+\xi(P).
\]
The last equality is \cite[(7.3)]{Chen}. The intercept $\xi$
is independent of width and enclosing box. On a box at its full
width $H\ell$ the cost is nonnegative and submodular, so the
costs of a union and intersection add up to at most the sum of
the two original costs. Subband costs can be taken at this
same width.

Let $\Pgood_0$ be the retained primes of Proposition~\ref{prop:retain}.
For $Q$ assembled from regular profiles $Q_i$ on finitely many
disjoint short intervals, Chen's equal-rank estimate
\cite[Lemma 8.2]{Chen} gives
\begin{equation}\label{eq:degree}
 \mathcal R(Q):=\sum_{p\in\Pgood_0,\ r\ge1}\log p
 \int e^t Q(t,y)\,\E_p Q(t+r\log p,yk_p^r)\dd t\,dy
 \le \muq(Q)\nuq(Q)+\sum_i\xi(Q_i).
\end{equation}
Here $\E_p$ averages over local evaluations. Interval endpoints
have measure zero. There is no implicit constant in this input.
We use it separately for each field.

\section{Signs on two intervals}\label{sec:sign}

Use the representation $\sigma=\Sym^m(\C^2)$ on $\HH$ or the
following representation on $\Pin$,
\[
 \sigma(z)=\operatorname{diag}(z^m,z^{-m}),\qquad
 \sigma(j)=\begin{pmatrix}0&(-1)^m\\1&0\end{pmatrix}.
\]
These matrices satisfy the defining relations. In either case
$\tr\sigma(h_p^r)=A_m(p^r)$, since every element of $\T j$
squares to $-1$. Let $\mathcal V$ consist of zero and both signs
of the real and imaginary parts of the entries of $\sigma$.
Each $v\in\mathcal V$ is bounded by one and has mean zero
conditional on each $c$. Indeed the symmetric power has no
fixed vector, and on either CM component the entries are
linear combinations of the two nonconstant circle characters.

Fix $h>0$ sufficiently small in terms of $E$, with $4h<\log 2$.
On $I=(T,T+h)$ partitioned into at most $N$ intervals $D$ allow
\begin{equation}\label{eq:test}
 f(t,g,c)=s_D(c)v_D(g),\qquad
 s_D:\Gamma\to\{-1,1\},\quad v_D\in\mathcal V\quad(t\in D).
\end{equation}
No conjugacy condition is imposed on the signs.

\begin{lemma}\label{lem:cost}
Put $H=4e^{-T/2}$ and $w_0=hH$. The function
$P_f=\one_I e^{-t/2}(2+f)$ is the average of two functions
$P_f^\pm$, each between zero and $H$, regular on each piece, with
\[
 \sum_D C_{w_0}(P_f^\pm\one_D)
       \ll_{E,m} 1+R_F+\log(2N).
\]
\end{lemma}

\begin{proof}
We first need the two profiles of \cite[Lemma 8.3, (8.7)]{Chen}
for each of the finitely many $v\in\mathcal V$, before selecting
any signs. They average to $\one_I e^{-t/2}(2+v(g))$ and have
cost $O_{E,m}(1)$ at $w_0$. We explain why this use of the lemma
has no dependence on $F$.

Forget all finite labels except the restriction to $F_0$, where
$F_0=\Q$ or $K$ according as $E$ is non-CM or CM. A label for
$F_0$ is the union of its extensions to $F$. In the coefficient
diagram this is exactly the flag for $F_0$, so one uses
\OA~(6.57) over $F_0$ itself. This equality passes through the
construction by the refinement rule in \cite[\S5]{Chen}.
For the angular part, the bandwidth and the curve are chosen before
retaining $F$ in \cite[Sections 2--5]{Chen}.
The one-coordinate estimates in the proof of
\cite[Proposition 6.1(iii), pp.~24--25]{Chen} use \OA~(9.35)
before any finite partition. In the CM case, reducing a raw
quaternion to $\Pin$ uses the integral splitting over cosets
of \OA, Lemma 9.17. The cost of any such coset event is bounded
by the full box cost, since the complementary cut has nonnegative
cost and the splitting is integral. The subsequent component
correction factors through $F_0$. Thus only fixed data enter
the level integral bound. The proof of \cite[(8.9)]{Chen} passes this bound
to fixed polynomials by sums, maxima, minima and polarization.
The entries here are such polynomials in quaternion coordinates
on each component. For clarity, apply that bound to
$V=e^{-(t-T)/2}(2+v)/4$ with age variable $u/H$. The values of
$V$ stay a fixed distance from zero and one. Integrating the
costs of $\{u/H<V\pm a\}$ together for small positive $a$ gives
$O_{E,m}(hH e^T H)=O_{E,m}(1)$ at full width. Some common $a$
therefore gives both required profiles $H(V\pm a)$ on $I$.
This argument uses the same slots as \eqref{eq:degree}.

Write $C=C_{w_0}$ and $B=H\one_I$. For any of these profiles $P$,
\[
 \sum_D C(P\one_D)-C(P)
 \le \sum_D C(B\one_D)-C(B).
\]
Indeed, with $W$ the other pieces, apply submodularity to
$W+P\one_D$ and $B\one_D$ to replace one piece at a time.
For $\ell_D=|D|$, \eqref{eq:cost} bounds each full subbox cost by
\[
 O_E\big(\ell_D\{h+\log(2/\ell_D)+R_F\}\big),
\]
since $e^TH^2=16$. Summing uses
$\sum_D\ell_D\log(2/\ell_D)\le h\log(2N/h)$.
In particular the discriminant contributes $\sum_D\ell_D R_F=hR_F$
per fixed profile. Subdivision introduces the logarithm of the number
of pieces but no multiplier on $R_F$.

On $D$ intersect the profile for $v_D$ with the labels of
positive sign and the one for $-v_D$ with those of negative sign.
Take their union, separately for each choice of superscript.
The two label sets together cost at most the same displayed
bound by \eqref{eq:cost}. The two profile restrictions cost at
most the sum over the fixed list. Nonnegativity and submodularity
finish the proof.
\end{proof}

\begin{lemma}\label{lem:pair}
Let $I,I'$ be disjoint intervals of length $h$, in increasing
order. For tests $f,f'$ as in \eqref{eq:test}, each with at most
$N$ pieces, the absolute value of the following expression is
$\ll_{E,m}1+R_F+\log(2N)$.
\begin{equation}\label{eq:pair}
 \sum_{p\in\Pgood_0,\ r\ge1}\frac{\log p}{p^{r/2}}
 \int_{I\cap(I'-r\log p)}\int_J
 f(t,y)\,\E_p f'(t+r\log p,yk_p^r)\,dy\dd t .
\end{equation}
\end{lemma}

\begin{proof}
Apply \eqref{eq:degree} to the sum of one profile from each
interval in Lemma~\ref{lem:cost}, then average the two choices on
each interval independently. Since $h<\log 2$, only comparisons
from $I$ to $I'$ occur. Each comparison is bilinear in the two
profiles. Its mean is the comparison of their means by independence. Thus the left side averages exactly to
$\mathcal R(P_f+P_{f'})$. On the right the cross terms of
$\muq\nuq$ also factor by independence. The same-interval terms
are $O(1)$ even before averaging, since $h^2H^2e^{T+h}=O(1)$
on either interval. Each intercept is bounded above by its cost
at the corresponding $w_0$. We obtain
\[
 \mathcal R(P_f+P_{f'})-\muq(P_f+P_{f'})\nuq(P_f+P_{f'})
 \ll_{E,m} 1+R_F+\log(2N)
\]
as a one-sided inequality. The product on the left is independent
of the tests, by their zero means. In $\mathcal R$ both linear
terms vanish by Haar invariance. The bilinear term is exactly
\eqref{eq:pair}.

For the constant terms put $B_0=\one_I+\one_{I'}$.
With all primes included the product minus the scalar comparison
equals $4K_0[B_0,B_0]$ in \OA~(11.7). Indeed symmetrizing the
product gives $\cosh((t-s)/2)$, and each forward prime shift
is half the sum of both directions. This is $O(1)$ by the four
rectangle estimates of \OA, Lemma 11.4. Removing primes costs
at most a constant times
\[
 1+\sum_{p\mid\operatorname{disc}F}\frac{\log p}{\sqrt p-1}
 \ll 1+R_F .
\]
In fact the local different exponent at a ramified prime is at
least $e_p-1$, so in a Galois field its contribution to $R_F$
is at least $(1-1/e_p)\log p\ge(\log p)/2$.
This gives the upper bound. Replacing $f'$ by $-f'$ gives the lower
bound with the same constants.
\end{proof}

\section{From signs to vectors}\label{sec:matrix}

Expanding the finite representation entry by entry could introduce
a loss growing with $n$. We use the following elementary form of
a sign representation, related to the real Grothendieck inequality
\cite{Pisier}.

\begin{lemma}\label{lem:sign}
For real unit vectors $x_a,y_b$ in a common finite dimensional
space, the array $(x_a\cdot y_b)_{a,b}$ is an absolutely convergent
linear combination of averages of arrays $s(a)s'(b)$ of signs.
The sum of the absolute coefficients is at most $\sinh(\pi/2)$.
\end{lemma}
\begin{proof}
For a standard Gaussian vector $Z$ use the signs of $Z\cdot x_a$
and $Z\cdot y_b$. Rotation invariance in the plane of the two
vectors gives disagreement probability $\arccos(x_a\cdot y_b)/\pi$,
also valid for parallel vectors. Their mean product is
$u_{ab}=2\arcsin(x_a\cdot y_b)/\pi$. Expand $\sin(\pi u_{ab}/2)$
in its power series. Each odd power is obtained by multiplying
independent copies of the sign pair. The absolute coefficients
sum to the stated constant.
\end{proof}

Let $i(t),j(s)$ be the indices of cells in partitions of $I,I'$
as in Lemma~\ref{lem:pair}, with at most $N$ cells on each side.
For vectors of norm at most one in a common complex Hilbert space
put
\[
 K(t,c;s,c')=\langle U_{i(t),c},V_{j(s),c'}\rangle ,
 \qquad \langle U,V\rangle=U^*V.
\]
Write $\lambda=r\log p$ and $b_\lambda=(\log p)e^{-\lambda/2}A_m(p^r)$
for $p\in\Pgood_0$. We have suppressed the finite character in
$b_\lambda$ so that a single estimate will cover both applications.

\begin{proposition}\label{prop:vectors}
With the actual local Frobenius at each evaluation,
\[
 \left|\sum_\lambda b_\lambda
 \int_{I\cap(I'-\lambda)}
 \E_p\frac1d\sum_{c\in\Gamma}
 K(t,c;t+\lambda,cf_p^r)\dd t\right|
 \ll_{E,m}1+R_F+\log(2N).
\]
The implied constant is independent of the vector dimension.
\end{proposition}
\begin{proof}
The vectors span a finite dimensional space. Add mutually orthogonal
coordinates on the two sides to complete their norms to one without
changing the cross products. Apply Lemma~\ref{lem:sign} to the
underlying real vectors, then to $\ii U,V$ to recover the imaginary
part. It suffices to treat signs depending on the cell and the finite
label. The series is absolutely summable and only finitely many
shifts meet the rectangle.

In \eqref{eq:pair} use these signs and expand the fixed sum
\[
 \sum_{a,b}\overline{\sigma(g)_{ab}}\sigma(g')_{ab}
      =\tr\sigma(g^{-1}g')
\]
into real and imaginary entries. Each term uses tests of the form
\eqref{eq:test}. Since $g'=gh_p^r$, the trace equals $A_m(p^r)$
at every evaluation. The remaining integrand depends on the finite
label, whose marginal under Haar probability is uniform, including
in the CM case. This proves the estimate.
\end{proof}

\section{Choosing intervals separately in each class}\label{sec:sharp}

The key is to encode a whole list of cutoffs without paying for
its length. A column of the matrix of comparisons will store two
end pieces per interval at each scale. Their \emph{squared} costs
add, even when the cuts depend on the Frobenius class.

\begin{lemma}\label{lem:shell}
Fix $D\ge2h$. For each class $C$ take any finite disjoint list
of intervals $B_{C,j}$ in $(e^{D-h},e^D]$. Define
\[
 Z_{C,j}=\sum_{\substack{p^r\in B_{C,j},\ p\in\Pgood_0\\ f_p^r\in C}}
 b_{r\log p}.
\]
For a common disjoint list $B_j$ put
$Z_{\chi,j}=\sum_{p^r\in B_j,\ p\in\Pgood_0}b_{r\log p}\chi(f_p^r)$.
Then
\[
 \left(\sum_{C,j}|Z_{C,j}|^2/|C|\right)^{1/2}
 +\left(\sum_j|Z_{\chi,j}|^2\right)^{1/2}
 \ll_{E,m}(1+D)(1+D+R_F).
\]
\end{lemma}

\begin{proof}
For the first norm fix complex coefficients with
$\sum_{C,j}|u_{C,j}|^2\le1$. Give an integer $n$ and a group
element $b$ the value
\[
 W(n,b)=u_{C,j}/\sqrt{|C|}\quad
       \text{if } b\in C,\quad n\in B_{C,j},
\]
and zero otherwise. We will bound $\sum_\lambda b_\lambda
W(e^\lambda,f_p^r)$ uniformly in the coefficients.

Use $I=(0,h)$ and $I'=(a,a+h)$, first for $a=D-h$ and then
for $a=D$. Divide each into $N=2^k$ equal cells, taking the
least $k\ge0$ with $he^{D+h}/N<1/3$. Thus $k=O(1+D)$.
Write $t_i,s_l$ for the centers and let $n_{il}$ be the nearest
integer to $\exp(s_l-t_i)$, breaking ties downwards. On any
actual comparison $s=t+\lambda$ in this cell pair,
\[
 |e^{s_l-t_i}-p^r|\le he^{D+h}/N<1/3.
\]
Consequently $n_{il}=p^r$ exactly, even when a prime power is
an endpoint. For a fixed column $l$, $n_{il}$ is nonincreasing
in $i$. The rows belonging to each interval therefore form a
consecutive block, possibly empty.

Decompose each such block into the maximal dyadic subblocks it
contains. At any one size at most two occur per interval, since
their parents must cross an endpoint, with the full block handled
separately. Fix that size and let $A(i)$ denote the unique
dyadic block of that size containing $i$. Work in the orthonormal
basis $e_{A,c}$ indexed by these blocks and group elements.
Take $U_{i,c}=e_{A(i),c}$. For each column $(l,c')$ construct
$V_{l,c'}$ as follows. For every $c$, use the class $C$ of
$c^{-1}c'$. In each selected subblock $A$ of the rows for
$B_{C,j}$ put
\[
 (V_{l,c'})_{A,c}=u_{C,j}/\sqrt{|C|}.
\]
Set unused coordinates to zero. Disjointness prevents overwriting.
As $c$ varies, exactly $|C|$ choices give the same class $C$.
It follows that
\[
 \|V_{l,c'}\|^2\le
 \sum_{C,j}|C|\cdot 2|u_{C,j}|^2/|C|\le2.
\]
Summing the inner products over sizes gives
$W(n_{il},c^{-1}c')$. At $c'=cf_p^r$ this value is independent
of $c$ and of the choice of Frobenius representative.

For the second norm take $\sum_j|u_j|^2\le1$ and use the same
construction on the common list. Replace the coordinate indexed
by $c$ in each block by a matrix space with the Hilbert--Schmidt
norm. Set $X_c=\tau(c)/\sqrt n$, where $n=\dim\tau$.
Use $X_c$ in the row block $A(i)$ and $u_jX_{c'}$ in each selected
column block for $B_j$. The column norm squared is at most
$2\sum_j|u_j|^2$, and the sum of the inner products now gives
$u_j\chi(c^{-1}c')$ on $B_j$, zero elsewhere.

Apply Proposition~\ref{prop:vectors} after dividing the column
vectors by $\sqrt2$. Each size costs $O_{E,m}(1+R_F+\log(2N))$.
There are $k+1$ sizes. Finally the two rectangles contribute
lengths $h-|\lambda-(D-h)|$ and $h-|\lambda-D|$ on
$D-h<\lambda\le D$. These add to $h$, and the encoded value
vanishes off that band. Divide by $h$ and take the supremum over
coefficients in each construction. This proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{thm:main} and \ref{thm:variation}]
Fix the disjoint lists and regard all the sums in each norm as
coordinates of one vector, with the factors $1/\sqrt{|C|}$ in
the class case. Intersect the lists with the band in
Lemma~\ref{lem:shell}. Its estimate still holds when every interval
is also cut at the same upper endpoint $e^z$, since this gives
another admissible list. Thus vector partial summation with
$e^{\lambda/2}$ costs at most $2e^{D/2}$. Add the bands in norm
for $D=\log x,\log x-h,\ldots$ while $D\ge2h$. The remaining
range is empty since $2h<\log 2$. The geometric sum gives
$O_{E,m}(\sqrt x\,L(L+R_F))$. Restoring the fixed auxiliary primes
costs $O_{E,m}(L)$ by the triangle inequality. Each prime power
belongs to at most one coordinate of each vector.

The same observation bounds the cost of removing all $r\ge2$
by $O_m(\sqrt x\log(2x))$, since each $p\le\sqrt x$ contributes
at most $(m+1)\log x$. Partial summation with $1/\log t$ now gives
$O_{E,m}(\sqrt x(L+R_F))$. Indeed the integral is bounded by a
constant times $\int_2^x t^{-1/2}(1+R_F/\log t)\dd t$.
All estimates are uniform in the lists, proving
Theorem~\ref{thm:variation}. A single interval gives
Theorem~\ref{thm:main}.
\end{proof}

\section{What the estimate says about Euler products}\label{sec:CM}
For a fixed twist choose $h_p$ as above and put
$U_p=\sigma(h_p)\otimes\tau(f_p)$. For $\re s>1$ the logarithm
of the incomplete product $\prod_{p\in\Pgood}\det(1-U_pp^{-s})^{-1}$
is
\[
 n\sum_{p\in\Pgood,\ r\ge1}
 \frac{(\log p) A_m(p^r)\chi(f_p^r)}
      {p^{rs}\log(p^r)} .
\]
By \eqref{eq:power} and partial summation this converges locally
uniformly for $\re s>1/2$. Exponentiation gives a holomorphic
nonvanishing continuation there. This fixed-twist consequence is
already contained in \cite[Theorem 8.1]{Chen}.

\paragraph{A CM example over a possibly nonnormal field.}
Suppose $E$ has CM and let $\psi$ be its unitary Hecke character
over $K$. For any finite extension $M/K$ take $F/\Q$ Galois
containing $M$ and take $\tau$ to be the permutation action on
$\Gamma/\gal(F/M)$. Set $\psi_M=\psi\circ\Nm_{M/K}$.
Away from the omitted primes the product just considered equals
\[
 L_M^S(s,\psi_M^m)\,L_M^S(s,\overline{\psi_M}^{\,m}),
\]
where $S$ consists of places above the omitted primes.
To see this, a Frobenius cycle of length $b$ corresponds to a
prime of $M$ of residue degree $b$ and contributes
$\det(1-p^{-bs}\sigma(h_p)^b)$ to the reciprocal polynomial.
At a split prime the two eigenvalues are the $mb$th powers of
the conjugate unitary CM values, in either order. At an inert
prime $b$ is even. Both eigenvalues equal $(-1)^{mb/2}$,
since the CM value at $(p)$ is $-1$ by comparison with
$1+T^2$ in the local polynomial
\cite[II, Theorem 10.5]{Silverman}, \cite[Theorem 2.2]{PT}.
These are precisely the two values obtained by taking the norm
to $K$. This check also explains the even prime powers in the
definition of $A_m$.

The two characters have nonzero angular weights at infinity, so
their Hecke functions are entire. Restoring finitely many Euler
factors does not affect nonvanishing in $\re s>1/2$.
For a finite-order twist over $M$, apply the same argument to
its cyclic class field. The Hecke function there factors over
all characters of the cyclic group by induction, and each factor
is entire for the same reason. Each is therefore nonvanishing
in that half-plane. This application retains the archimedean
type obtained by norm from $K$. It does not address independent
real parameters at different infinite places.

\paragraph{Acknowledgment.}
OpenAI Codex assisted with the mathematical arguments, literature
comparison, computational checks and writing.


\small
\begin{thebibliography}{HKLMTW}
\setlength{\itemsep}{2pt}\raggedright
\bibitem[BK]{BK}
A. Bucur and K. S. Kedlaya,
\href{https://arxiv.org/abs/1301.0139}{An application of the effective Sato--Tate conjecture},
arXiv:1301.0139 (2013).

\bibitem[C1]{Chen}
W. Chen,
\href{https://hexagonmath.org/2612.04694v1}{Joint Frobenius distributions for elliptic curves over $\Q$ and the strong Tate conjecture},
Hexagon 2612.04694v1 (2026).

\bibitem[C2]{ChenII}
W. Chen,
\href{https://hexagonmath.org/2612.04779v1}{Joint Sato--Tate for elliptic curves over arbitrary number fields},
Hexagon 2612.04779v1 (2026).

\bibitem[C3]{Joint}
W. Chen, \href{https://hexagonmath.org/2612.09214v1}{Quantitative Sato--Tate for joint Frobenius spectra of abelian varieties},
Hexagon 2612.09214v1 (2026).

\bibitem[LL]{LL} A. Lewko and M. Lewko,
\href{https://arxiv.org/abs/1111.6190}{A variational Barban--Davenport--Halberstam theorem},
arXiv:1111.6190.

\bibitem[BSD]{BSD} OpenAI,
\href{https://github.com/openai/math/blob/0364b3e06d1c3b91010358658966a9ae79491f15/preprints/The-Birch-and-Swinnerton-Dyer-conjecture-for-abelian-varieties-over-number-fields-December-25-2026/paper.pdf}{The Birch and Swinnerton-Dyer conjecture for abelian varieties over number fields},
25 December 2026, Sections~9 and 11.

\bibitem[Pi]{Pisier}
G. Pisier,
\href{https://arxiv.org/abs/1101.4195}{Grothendieck's theorem, past and present},
arXiv:1101.4195v3 (2011).

\bibitem[HKLMTW]{HKLMTW}
T. Hammonds, C. Kothari, N. Luntzlara, S. J. Miller, J. Thorner
and H. Wieman,
\href{https://arxiv.org/abs/1906.07903v2}{The explicit Sato--Tate conjecture for primes in arithmetic progressions},
arXiv:1906.07903v2 (2021).

\bibitem[EC]{EC}
OpenAI,
\href{https://github.com/openai/math/blob/82134501e62799757b9ca899d24403885c3dd1bf/preprints/The-Riemann-hypothesis-for-elliptic-curves-over-Q-and-their-symmetric-powers-December-19-2026/paper.pdf}{The Riemann hypothesis for elliptic curves over $\Q$ and their symmetric powers},
19 December 2026,
\href{https://github.com/openai/math/blob/82134501e62799757b9ca899d24403885c3dd1bf/preprints/The-Riemann-hypothesis-for-elliptic-curves-over-Q-and-their-symmetric-powers-December-19-2026/build/main.tex}{source at revision \texttt{82134501e627}}.
We use Chapters 5--6 and 8--11.

\bibitem[PT]{PT}
A. Panidapu and J. Thorner,
\href{https://arxiv.org/abs/2105.11093v2}{Short-interval sector problems for CM elliptic curves},
arXiv:2105.11093v2 (2022).

\bibitem[Sil]{Silverman}
J. H. Silverman,
\href{https://doi.org/10.1007/978-1-4612-0851-8}{\emph{Advanced Topics in the Arithmetic of Elliptic Curves}},
Graduate Texts in Mathematics 151, Springer, 1994.

\bibitem[W]{Wong}
P.-J. Wong,
\href{https://doi.org/10.1016/j.jnt.2018.09.010}{On the Chebotarev--Sato--Tate phenomenon},
\emph{J. Number Theory} \textbf{196} (2019), 272--290.
\end{thebibliography}
\end{document}